\documentclass[11pt,a4paper]{article}
\usepackage[T1]{fontenc}
\usepackage[utf8]{inputenc}
\usepackage{lmodern,amsmath,amssymb,amsthm,microtype}
\usepackage[margin=27mm,top=28mm,bottom=26mm,headheight=14pt]{geometry}
\usepackage{xcolor,fancyhdr}
\definecolor{ink}{HTML}{193D50}
\definecolor{link}{HTML}{15586E}
\usepackage[colorlinks=true,linkcolor=link,citecolor=link,urlcolor=link,bookmarksnumbered=true]{hyperref}
\hypersetup{pdftitle={Recovering Successor from Unlabelled Additive Delays},pdfauthor={Etsuo Kato},pdfsubject={First-order definability of order and successor},
  pdfkeywords={First-order definability, numerical semigroups, quantifier rank, successor, additive bases}}
\DeclareMathOperator{\Up}{Up}
\DeclareMathOperator{\Cov}{Cov}
\DeclareMathOperator*{\lcm}{lcm}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}
\newtheorem{example}[theorem]{Example}
\newtheorem{remark}[theorem]{Remark}
\title{\vspace{-12mm}\color{ink}\bfseries Recovering Successor from\\Unlabelled Additive Delays}
\author{Etsuo Kato}
\date{2 January 2027}
\begin{document}
\maketitle
\begin{abstract}

For a fixed nonzero additive submonoid $H$ of $N=\mathbb N_0$, we observe only whether $y-x\in H$. Write $d=\gcd(H\setminus\{0\})$. This relation is first-order interdefinable without parameters with the order on the separate residue chains modulo $d$. A bounded count of differences between forward cones recovers the step $d$, hence ordinary successor exactly when $d=1$. Even with finitely many parameters, the observation defines precisely the positive shifts divisible by $d$. For finitely many named observations the gcd and lcm of the individual steps together classify interdefinability. For $\langle 2,m\rangle$ with $m\ge3$ odd, the minimum quantifier rank for successor is exactly $\lceil\log_2((m+1)/2)\rceil$, even allowing finitely many parameters. Thus no single first-order formula works over all numerical semigroups. In a table of translates of one injective sequence with offsets ranging over $H$, the minimum number of parameters for ordinary addition is $d-1$. For arbitrary delays we give a rank-dependent necessary condition for order recovery and an example in which order is definable although no bounded sumset is cofinite.


\end{abstract}

\section{Introduction}\label{sec:1}

Suppose a device reports whether a delay of two, three, or any sum of these delays could have occurred. The report omits the chosen summands and their number. In particular a delay of one is never reported. Can the observation nevertheless identify the next instant?

We work on $N=\mathbb N_0$. The language has equality and one binary predicate
\begin{equation}\label{eq:1}
D_H(x,y)\quad\Longleftrightarrow\quad y-x\in H.
\end{equation}
Here $H$ contains $0$, is closed under addition and contains a positive integer. Arithmetic in this display describes the interpretation externally. Throughout, definability means first-order definability without parameters unless specified. Formulas may depend on the fixed monoid. Write $d=\gcd(H\setminus\{0\})$ and
\[
x\preceq_d y\quad\Longleftrightarrow\quad y-x\in dN.
\]
\begin{theorem}\label{res:1.1}
On $N$, $D_H$ and $\preceq_d$ are interdefinable. The positive constant shifts definable from $D_H$, even allowing finitely many parameters, are precisely the positive multiples of $d$.

\end{theorem}

Sections~\ref{sec:2}--\ref{sec:4} prove interdefinability and construct the shifts. Section~\ref{sec:5} proves the converse with parameters. A single step does not in general give its transitive closure in first-order logic. Here the order can be defined directly by bounding just one of two set differences. Section~\ref{sec:6} compares an iteration table with its projection. Section~\ref{sec:7} classifies finite families of observations. Section~\ref{sec:8} matches a rank lower bound from elimination of integer inequalities with a definition using paths of strict steps and a final incomparability test. Section~\ref{sec:9} shows that a rank-$q$ definition of chain order forces gaps in the difference set $\Delta_{2^{q+1}+1}$ to be bounded.

\noindent \textbf{Related work.} For $d=1$, \eqref{eq:1} restricts the numerical-semigroup order on $\mathbb Z$ studied by Chappelon and Ramírez Alfonsín \cite{chappelon} to $N$. See also \cite{hilbert} for semigroup posets in higher dimensions. García-Sánchez \cite{garcia} recovers a numerical semigroup from the isomorphism type of its finite gap poset. For the related reconstruction of $S$ from $(S,\le_S)$, see the discussion of the $\nu$ sequence and the work of Bras-Amorós in \cite[Section 2]{garcia}. Our domain includes every nonnegative integer, and we ask which relations can be defined on that domain. Section~\ref{sec:5} also distinguishes this question from recovery up to isomorphism. Semenov and Soprunov study reducts of successor and order on the two-sided integers \cite{successor,order}. Here each chain has a first point. The classical numerical-semigroup fact we need \cite{rosales} has a short proof below.

\section{The shape of the observation}\label{sec:2}

\begin{lemma}\label{res:2.1}
Put $L=H/d$. There is a nonnegative integer $c$ such that $[c,\infty)\cap N\subseteq L$.

\end{lemma}

\begin{proof}
Take $p>0$ in $L$. The image of $L$ modulo $p$ is a submonoid of a finite group, hence a subgroup since each element's inverse is a nonnegative multiple of it. The image generates the full group by the gcd condition (a finite subset already has gcd one, by stabilization of successive gcds). Choose a representative in $L$ for each class. Every integer at least their maximum is one representative plus a nonnegative multiple of $p$.
\end{proof}

The least such $c$ is the conductor of $L$. Write $F=N\setminus L$.

\begin{lemma}\label{res:2.2}
The formula $\exists z\,(D_H(x,z)\land D_H(y,z))$ defines congruence modulo $d$.

\end{lemma}

\begin{proof}
A common upper bound gives congruence by subtraction. In the other direction choose a sufficiently large point of the common residue class and apply Lemma~\ref{res:2.1} twice.
\end{proof}

Thus the components can be recognized collectively. Nothing in this formula orders one component relative to another.

\section{A bounded signed difference}\label{sec:3}

For sets with finite symmetric difference put
\begin{equation}\label{eq:2}
\delta(A,B)=|A\setminus B|-|B\setminus A|.
\end{equation}
For three pairwise finitely differing sets, summing the identity
$\mathbf1_A-\mathbf1_C=(\mathbf1_A-\mathbf1_B)+(\mathbf1_B-\mathbf1_C)$
over the union of the differences proves additivity. For a permutation $g$ with $g^{-1}A\triangle A$ finite, $\delta(g^{-1}A,A)$ is the transfer character of \cite[Section 4.H]{cornulier}. The logical use of \eqref{eq:2} below requires a fixed bound on the size of a single step.

\begin{proposition}\label{res:3.1}
Suppose $U_i$ is a uniformly definable family indexed by $N$, possibly consisting of sets of tuples in auxiliary sorts. Assume for every $i$ that
\[
|U_i\triangle U_{i+1}|\le K,\qquad \delta(U_i,U_{i+1})=b\ne0.
\]
Then successor is definable.

\end{proposition}

\begin{proof}
For fixed $j$ the statement that a formula has exactly $j$ solutions says that $j$ distinct witnesses exhaust the solutions, with absence of witnesses for $j=0$. Write $B_{K,b}(x,y)$ for the disjunction over $r,s\ge0$, $r+s\le K$, $r-s=b$, specifying exactly $r$ solutions in $U_x\setminus U_y$ and $s$ in $U_y\setminus U_x$. Every consecutive pair passes this test. Externally, telescoping along a finite interval gives $\delta(U_x,U_y)=b(y-x)$, in either direction. Hence only consecutive pairs pass.
\end{proof}

The same test can be used separately on disjoint chains if sets on different chains have infinite symmetric difference. Neither a counting quantifier nor a variable finite bound is involved.

\section{Recovering the missing step}\label{sec:4}

\begin{theorem}\label{res:4.1}
The graph of $x\mapsto x+d$ is definable in $(N,D_H)$.

\end{theorem}

\begin{proof}
Let $U_x=x+H$ and take $K=|L\triangle(1+L)|$, finite by Lemma~\ref{res:2.1}. Indeed $L\triangle(1+L)\subseteq[0,c]$. For $n\ge c+1$ we have
\[
\begin{aligned}
\delta(U_x,U_{x+d})
&=|L\cap[0,n]|-|(1+L)\cap[0,n]|\\
&=|L\cap[0,n]|-|L\cap[0,n-1]|=1.
\end{aligned}
\]
The first equality uses the injection $i\mapsto x+di$. By telescoping, on each chain
\begin{equation}\label{eq:3}
\delta(U_x,U_y)=(y-x)/d.
\end{equation}
Across chains the cones are disjoint and infinite. Thus $B_{K,1}$ defines exactly the stated graph.
\end{proof}

\begin{example}\label{res:4.2}
For $H=\langle 2,3\rangle$ the differences at the next instant are $\{x,x+2\}$ and $\{x+1\}$. Testing counts $(2,1)$ suffices. The forward cone is not nested in the preceding cone. For $\langle4,6\rangle$ the same counts recover a step of two.

\end{example}

\begin{proof}[Proof of interdefinability in Theorem~\ref{res:1.1}]
Write $C(x,y)$ for the common-upper-bound test of Lemma~\ref{res:2.2}. Then
\begin{equation}\label{eq:4}
\begin{aligned}
x\preceq_d y\iff{}
&C(x,y)\ \land\\
&\bigvee_{s=0}^{|F|}
\left(|U_y\setminus U_x|=s\ \land\ |U_x\setminus U_y|\ge s\right).
\end{aligned}
\end{equation}
If $y=x+nd$ with $n\ge0$, every element of $U_y\setminus U_x$ has the form $x+jd$ with $j\in F$. Thus the first count is at most $|F|$, and \eqref{eq:3} gives the inequality. Conversely the test forces the same chain and nonnegative signed difference. Each lower bound uses just $s$ distinct witnesses.

For the reverse definition let $S_d$ be the cover relation of $\preceq_d$, and $S_d^j$ its fixed $j$-fold composition, with $S_d^0$ equality. Then
\[
D_H(x,y)\iff
x\preceq_d y\ \land\ \bigwedge_{j\in F}\neg S_d^j(x,y).
\]
Equivalently, one can recover the order by adjoining the finitely many graphs $S_d^j$ for $j\in F$ to $D_H$ after Theorem~\ref{res:4.1}. This includes the empty gap set.
\end{proof}

\begin{corollary}\label{res:4.3}
If $E\subseteq dN$ and $dN\setminus E$ is finite for some $d\ge1$, then $D_E(x,y)\iff y-x\in E$ is interdefinable with $\preceq_d$.

\end{corollary}

\begin{proof}
Use $L=E/d$ throughout Lemma~\ref{res:2.2} and this section. Cofiniteness supplies $c$ directly. When $0\notin E$, the deletion of $S_d^0$ removes equality. Two consecutive sufficiently large indices belong to $L$, so $\gcd(E\setminus\{0\})=d$. Interdefinability transfers the automorphism and shift conclusions of Section~\ref{sec:5} to this case.
\end{proof}

\section{Symmetries and expressive limits}\label{sec:5}

\begin{proposition}\label{res:5.1}
The automorphism group is the symmetric group on $d$ letters, acting by
\[
r+di\longmapsto \pi(r)+di,\qquad 0\le r<d.
\]
Here $\pi$ is any permutation of $\{0,\ldots,d-1\}$. Two such delay structures on $N$ are interdefinable exactly when their gcds agree.

\end{proposition}

\begin{proof}
The minimal elements of the recovered order may be permuted arbitrarily. Their successive covers force all other images, and each displayed map preserves the order.

For $k=ud+s$ with $0<s<d$, let $\sigma$ exchange chains $0$ and $s$. Then $\sigma(0)+k=s+k>k>k-s=\sigma(k)$, so the graph of the shift by $k$ fails invariance. Every positive multiple of $d$ is obtained by composition.

Interdefinability therefore forces equality of the least positive shifts. Section~\ref{sec:4} gives sufficiency.
\end{proof}

In the next lemma a finite gap consists of the unmarked points between consecutive distinct marked points in a chain or before its first marked point. The remaining tail is infinite, and is the whole chain if there are no marks.

\begin{lemma}[interval test]\label{res:5.2}
In a finite disjoint union of copies of $(N,<)$, compare two tuples with the same assignment to chains, equality and within-chain order. If corresponding finite gaps, including initial gaps, have equal numbers of unused points or both have at least $2^q-1$, the tuples agree on formulas of quantifier rank at most $q$. Fixed parameters are included in the tuples.

\end{lemma}

\begin{proof}
This is the usual order game argument (compare \cite[Chapter 3, Theorem 3.6]{libkin} for finite orders). At rank zero only comparisons matter. For $q\ge1$ put $t=2^{q-1}-1$. Match equal gaps exactly. In two gaps of size at least $2t+1$, match the number of unused points on a side if it is below $t$, and otherwise leave at least $t$ on either side. Both sides cannot be short. In infinite tails match the distance from the start of the tail, using the chain minimum on an unmarked chain. Repeated points are matched identically. The new gaps satisfy the rank $q-1$ condition in either direction, proving the assertion by induction on formulas.
\end{proof}

\begin{proof}[Completion of Theorem~\ref{res:1.1}]
Fix $k>0$ with $d\nmid k$. Translate a proposed definition with its parameters to the chain language and let $q$ be the resulting quantifier rank. Choose $x>\max(\{0\}\cup \mathcal A)+d(2^q+1)$, where $\mathcal A$ is the finite parameter set. Compare $(x,x+k)$ and $(x,x+k+d)$. The two coordinates occupy distinct chains, and only the gap preceding the second coordinate changes among finite gaps. Both sizes exceed the threshold of Lemma~\ref{res:5.2}. The formula cannot distinguish the pairs.
\end{proof}

Even when $d=1$, addition is unavailable. In general compare $(x,2x)$ and $(x,2x+d)$ for arbitrarily large multiples $x$ of $d$. The interval test excludes doubling, hence addition, even with parameters. It likewise excludes parity in a single chain by comparing adjacent late points.

\begin{proposition}[isomorphism]\label{res:5.3}
The structures $(N,D_H)$ and $(N,D_{H'})$ are isomorphic exactly when $H=H'$.

\end{proposition}

\begin{proof}
An isomorphism carries cones to cones and preserves finite symmetric difference and its signed count. By \eqref{eq:3} the condition of finite symmetric difference with signed count one therefore transports $S_d$ to $S_{d'}$, even though the formula bounds may differ. Counting points with no predecessor yields $d=d'$. The isomorphism preserves the index in each chain. Applying it to $(0,jd)$ shows $jd\in H$ exactly when $jd\in H'$ for every $j\in N$.
\end{proof}

\section{What projection loses in an iteration table}\label{sec:6}

Consider a table with separate pure sorts for rows, time and states, observed through the graph of $T(a,n)=f(n+h_a)$, where $f$ is injective and the offsets range over $H$. This includes rows starting at different points of one injective orbit. We compare the full table with the binary relation obtained by forgetting which row realizes a delay.

The base rows, whose ranges contain every row range, are selected by $\forall a\,\forall n\,\exists t\ T(a,n)=T(b,t)$. These are precisely the rows with $h_b=0$, since only they reach $f(0)$. For such a row, projecting $T(a,x)=T(b,y)$ existentially over $a$ gives $D_H(x,y)$. We can quantify $b$ as well.

\begin{theorem}\label{res:6.1}
In the full table, allowing parameters from any of the three sorts, the minimum number of parameters needed to define ordinary addition is $d-1$. The same minimum holds for ordinary successor. In both cases time parameters alone attain the minimum. After projection no finite set of parameters suffices for addition, and for $d>1$ none suffices for successor.

\end{theorem}

\begin{proof}
By Section~\ref{sec:4} the chain order and its covers are available. Name $0,\ldots,d-2$ (an empty list for $d=1$). The remaining chain minimum $d-1$ is uniquely determined. Keeping the same rows for two comparisons gives
\[
\begin{aligned}
R(p,x,t,y)&\iff\exists a\,\exists b\,
(T(a,p)=T(b,x)\land T(a,t)=T(b,y))\\
&\iff x-p=y-t\in d\mathbb Z .
\end{aligned}
\]
Indeed $H-H=d\mathbb Z$ by Lemma~\ref{res:2.1}. For $0\le r<d$, define $V_r(x,t)$ by the disjunction of $R(s,x,s+r,t)$ over $0\le s<d$. If $s+r<d$ this point is a known minimum. Otherwise it is the $S_d$-successor of the minimum $s+r-d$. Exactly the residue $s$ of $x$ applies, giving $t=x+r$. Thus
\begin{equation}\label{eq:5}
x+u=y\iff\bigvee_{r=0}^{d-1}\exists t\,
(V_r(x,t)\land R(r,u,t,y)).
\end{equation}
In \eqref{eq:5}, $r$ is forced to be the residue of $u$. Addition gives order and hence successor.

A time parameter marks its chain, and a state parameter of the form $f(n)$ marks the chain of its unique preimage $n$. Rows and states outside the image of $f$ mark no chain. With fewer than $d-1$ parameters at least two chains are unmarked. Swap them as in Proposition~\ref{res:5.1}, fix all rows and unused states, and send $f(n)$ to $f(\sigma(n))$ for this swap $\sigma$. This fixes every chosen parameter and preserves the table since each offset is divisible by $d$. It cannot preserve successor, whose only automorphism on $N$ is the identity. The assertions after projection follow from Section~\ref{sec:5}.
\end{proof}

\section{Several named observations}\label{sec:7}

\begin{theorem}\label{res:7.1}
Let $H_1,\ldots,H_l$ be nonzero additive submonoids of $N$, with $l\ge1$. Put
\[
d_i=\gcd(H_i\setminus\{0\}),\qquad
g=\gcd_i d_i,\qquad M=\lcm_i d_i.
\]
The joint structure is interdefinable with $(N,\preceq_g,\preceq_M)$. Two such families on $N$ are interdefinable exactly when their pairs $(g,M)$ agree. The positive shifts definable even with finitely many parameters are exactly the positive multiples of $g$.

\end{theorem}

\begin{proof}
Relational composition in any fixed order gives the sum monoid $\sum_i H_i$, since increments are nonnegative. Since every summand contains zero, the sum contains each $H_i$, so its gcd divides $g$. Conversely every increment is a multiple of $g$. Theorem~\ref{res:1.1} recovers $\preceq_g$. Intersecting the recovered $\preceq_{d_i}$ gives $\preceq_M$. Conversely let $C_M$ denote comparability under $\preceq_M$. Then
\[
x\preceq_{d_i}y\iff x\preceq_g y\land
\bigvee_{0\le j<M/d_i}\exists z\,
(S_g^{j d_i/g}(x,z)\land C_M(z,y)).
\]
The disjunction lists precisely the allowed differences modulo $M$.

To prove necessity of both invariants, split each point externally as $a+Mn$ with $0\le a<M$. For fixed residues of all free variables and parameters, every formula translates into a formula on $g$ disjoint copies of $(N,<)$, with index $n$ placed on chain $a\bmod g$. Indeed equality requires equal residues and equal indices. For $\preceq_g$ require the same chain and compare indices, breaking ties by $a\le b$ for the two residues $a,b$. For $\preceq_M$ require equal residues and weak index order. Existential quantification splits into a finite disjunction over residues with the index restricted to the corresponding chain. We may name each chain by a unary predicate since the proof of Lemma~\ref{res:5.2} preserves these predicates.

For $g\nmid k$, the pairs $(x,x+k)$ and $(x,x+k+M)$ have identical residue assignments modulo $M$ across the two pairs, and their two indices lie on different chains within each pair. Fix $x\bmod M$ and take its index sufficiently large for the translated rank and parameters. Lemma~\ref{res:5.2} excludes a definition of this shift. Multiples of $g$ are already available.

Moreover every unary definable set with parameters is eventually periodic with period $M$. For each fixed residue, sufficiently late consecutive indices are indistinguishable by the same lemma. If $\preceq_e$ is definable, its section at zero is $eN$, so $e\mid M$ by applying eventual periodicity to a sufficiently large multiple of $e$. Thus $M$ is the largest $e$ with $\preceq_e$ definable, while $g$ is the least positive definable shift. This proves necessity.
\end{proof}

For a single observation $g=M=d_1$, so this recovers Theorem~\ref{res:1.1}. For example, $2N$ and $3N$ together yield ordinary order and congruence modulo six. The joint structure reduces to $\preceq_g$ alone exactly when $M=g$, equivalently when every $d_i=g$.

\section{Uniformity and quantifier rank}\label{sec:8}

A bound $c\le c_0$ on the conductor of $L=H/d$ gives uniform formulas for the step and order by taking $K=c_0+1$ and replacing $|F|$ by $c_0$ in \eqref{eq:4}. We quantify the failure of uniformity without this assumption. For a different question concerning limit theories of two-generator numerical semigroups see \cite{estrada}.

\begin{theorem}\label{res:8.1}
Let $m\ge3$ be odd, $H_m=\langle2,m\rangle$ and $\kappa=(m+1)/2$. In the language with just $D_{H_m}$ and equality, let $r_0(m)$ be the minimum quantifier rank of a parameter-free definition of successor and $r_*(m)$ the minimum allowing any finite tuple of parameters. Then
\begin{equation}\label{eq:6}
r_*(m)=r_0(m)=\lceil\log_2\kappa\rceil.
\end{equation}
It follows from \eqref{eq:6} that neither successor nor order is uniformly definable over this family, even with parameters chosen separately for each $m$.

\end{theorem}

\begin{proof}
Use two copies of indices, encoding $(i,0)$ by $2i$ for $i\ge0$ and $(i,1)$ by $2i-m$ for $i\ge\kappa$. This covers each nonnegative integer once. Every nonnegative even difference is allowed, and an odd difference is allowed exactly when at least $m$. Thus the test from $(i,a)$ to $(j,b)$ is
\[
\begin{array}{c|cc}
 & b=0 & b=1\\ \hline
a=0 & i\le j & i+m\le j\\
a=1 & i\le j & i\le j
\end{array}
\]
\noindent \textbf{Lower bound.} Fix the tags of all free variables, treating parameters as additional free variables. A formula of quantifier rank at most $q$ becomes a Boolean combination of tests
\begin{equation}\label{eq:7}
u-v\le \alpha+\beta m,\qquad
-2^q\le\alpha\le 2^q-1,\qquad |\beta|\le 2^q,
\end{equation}
where the coefficients are integers and $u,v$ are indices or the constants $0,\kappa$. The table gives the atomic bounds. Equality is false across tags and otherwise requires equal indices. Negation reverses the endpoints and sends $(\alpha,\beta)$ to $(-\alpha-1,-\beta)$, preserving the bounds.

For existential quantification, split by tag, imposing $z\ge0$ or $z\ge\kappa$ on the new index. In disjunctive normal form retain all conditions independent of $z$, simplifying self-comparisons first. Each conjunction has at least one lower bound. If there is no upper bound it imposes no further restriction. Otherwise each lower bound must be at most each upper bound, which also suffices over the integers. For example $u-z\le t_1$ and $z-v\le t_2$ give $u-v\le t_1+t_2$. Adding right sides gives constant terms between $-2^{q+1}$ and $2^{q+1}-2$ and coefficients of $m$ of absolute value at most $2^{q+1}$. This proves \eqref{eq:7} by induction, including universal quantifiers by negation.

Suppose $2^q<\kappa$. Choose $i$ greater than the maximum of $\kappa$ and all parameter indices by more than $2^q(m+1)$. With tags $(0,1)$ compare $(i,i+\kappa-1)$ and $(i,i+\kappa)$, encoding $(2i,2i-1)$ and $(2i,2i+1)$. For the second index minus the first, the only distinguishing threshold is $\kappa-1$. If $\beta\le0$, the right side of \eqref{eq:7} is at most $2^q-1\le\kappa-2$. If $\beta\ge1$, it is at least $m-2^q\ge\kappa$. Reversed comparisons reduce to these by negation. Differences between either moving index and any fixed index have absolute value greater than every allowed threshold in absolute value, with unchanged sign. Hence the pairs agree at rank $q$, proving the lower bound.

\noindent \textbf{Upper bound.} Write $D=D_{H_m}$ and put
\[
\Up(u,v)\iff D(u,v)\land u\ne v,\qquad
I(u,v)\iff\neg D(u,v)\land\neg D(v,u).
\]
Every step along $\Up$ increases the value by at least two, and a step of two is always possible. The relation $I$ holds exactly when the absolute difference is odd and at most $m-2$. For $t\ge0$ let $W_t(u,v)$ mean that a path of $t$ steps along $\Up$ leads from $u$ to a point incomparable with $v$. Thus $W_0=I$. We claim
\begin{equation}\label{eq:8}
y=x+1\iff W_{\kappa-1}(x,y)\land W_{\kappa-2}(y,x).
\end{equation}
If $y=x+1$, take only steps of two. The two endpoints $x+m-1$ and $y+m-3$ exceed the respective comparison points $y$ and $x$ by $m-2$. This also works for $m=3$, when the second path has length zero.

Conversely, the first endpoint is at least $x+m-1$ and at most $y+m-2$, so $y-x\ge1$. The second is at least $y+m-3$ and at most $x+m-2$, so $y-x\le1$. This proves \eqref{eq:8}.

For the rank count, $W_t$ is a composition of $t+1$ quantifier-free relations, with $I$ as the final factor. Any list of $n\ge1$ such factors admits a formula of rank at most $\lceil\log_2 n\rceil$. For $n=1$ there is no quantifier. For $n>1$ split into two blocks of sizes $\lfloor n/2\rfloor$ and $\lceil n/2\rceil$ and quantify their joining point. The joining quantifier adds one to the larger of the two block ranks. The two lists in \eqref{eq:8} have $\kappa$ and $\kappa-1$ factors. Their conjunction takes the maximum of the two ranks, giving rank at most $\lceil\log_2\kappa\rceil$ without parameters. This attains the lower bound. A uniform order formula would give a uniform successor formula by taking covers.
\end{proof}

\begin{remark}[a uniform shift]\label{res:8.2}
Keep $D=D_{H_m}$. The cover test $\Cov$ has rank one and picks out differences $2,m$, the two indecomposable positive elements. Define
\[
\begin{aligned}
P(x,y)\iff {}&\Cov(x,y)\land\exists z\bigl(\Cov(y,z)\\
&{}\land\forall w\,((D(x,w)\land D(w,z))\to
(w=x\lor w=y\lor w=z))\bigr).
\end{aligned}
\]
This rank-two formula uniformly defines the shift by two. For $y=x+2$ take $z=x+4$, since the only decomposition of four into two positive allowed delays is $2+2$. For $y=x+m$ both possible endpoints $x+m+2$ and $x+2m$ have the extra interval point $x+2$. Likewise $J(x,y):=\Cov(x,y)\land\neg P(x,y)$ defines the shift by $m$ with rank at most two.

Thus a single formula recovers the shift by two throughout the family, although the rank needed for the shift by one tends to infinity.

\end{remark}

\section{Delay sets without additive closure}\label{sec:9}

Let $E\subseteq N$ contain a positive element, $d=\gcd(E\setminus\{0\})$, and write $\Sigma_j$ for sums of at most $j$ elements of $E$, including the empty sum. Put $\Delta_j=\Sigma_j-\Sigma_j$ for $j\ge0$. These symmetric sets increase, satisfy $\Delta_i+\Delta_j=\Delta_{i+j}$ and exhaust $d\mathbb Z$ by Bézout.

After dividing by $d$, the condition $\Delta_j=d\mathbb Z$ for some $j$ is equivalent to finite arithmetic diameter in the sense of Nathanson \cite[Theorem 2 and Section 3 of the preprint]{nathanson}. Indeed a difference of two such sums uses at most $2j$ signed generators, and a word of length $n$ gives a difference of two sums of at most $n$ terms each. For comparison, Conant \cite[Theorem D(a) of the preprint]{conant} shows that if $(\mathbb Z,+,0,A)$ with $A\subseteq N$ does not define order, then for every fixed $j\ge1$ the $j$-fold sumset of $A$ has lower asymptotic density zero. Our language on $N$ provides only $D_E$.

\begin{proposition}\label{res:9.1}
If $\Sigma_j$ is cofinite in $dN$ for some $j$, then $D_E$ defines $\preceq_d$ without parameters.

\end{proposition}

\begin{proof}
The union of the first $j$ relational powers of $D_E$, together with equality, is $D_{\Sigma_j}$. Apply Corollary~\ref{res:4.3}.
\end{proof}

For example, let $E$ consist of the numbers whose binary digits are supported entirely at even positions or entirely at odd positions, counting from zero. Splitting the digits gives $\Sigma_2=N$, while every number congruent to three modulo four is missing from $E$.

\begin{theorem}\label{res:9.2}
If a formula of quantifier rank $q$ defines $\preceq_d$ from $D_E$ with finitely many parameters, then $\Delta_{2^{q+1}+1}$ is syndetic in $d\mathbb Z$, meaning that every sufficiently long block of consecutive lattice points meets it. In particular $\Delta_j=d\mathbb Z$ for some $j$.

\end{theorem}

\begin{proof}
Put $\ell=2^q$, $k=2\ell+1$, and suppose $\Delta_k$ is not syndetic. Since $\Delta_k$ is symmetric and omits a lattice point but contains zero, choose a positive $e\in dN\setminus\Delta_k$. Let $p$ be the largest parameter or zero if none. Arbitrarily long lattice blocks miss $\Delta_k$. Each lies on one side of zero and can be reflected to the positive side. Choose $c\in dN$ with $c>p$ so that
\begin{equation}\label{eq:9}
[c-p,c+e]\cap\Delta_k=\varnothing.
\end{equation}
Set $c'=c+e$. For $0\le j\le \ell$ put $\mathcal B_j(a)=(a+\Delta_j)\cap N$ for $a=c,c'$. Translation by $e$ carries $\mathcal B_j(c)$ bijectively onto $\mathcal B_j(c')$. Indeed, if $c+h<0\le c'+h$ for $h\in\Delta_j$, then $-h\in(c,c']\cap\Delta_k$, contradicting \eqref{eq:9}. Neither largest set contains any parameter $u$, since $c-u$ and $c'-u$ both lie in the interval disjoint from $\Delta_k$. The sets $\mathcal B_\ell(c)$ and $\mathcal B_\ell(c')$ are disjoint, and no $D_E$ edge joins them, since any intersection or edge would give $e\in\Delta_{2\ell+1}$.

Let $\rho(x)$ be the first level $j\le \ell$ at which $x$ belongs to either set, or $\ell+1$ if there is none. The involution swapping the two largest sets by translation and fixing the rest preserves levels. Along an edge levels differ by at most one, since adding or subtracting an element of $E$ increases the required index by at most one.

Compare $(c,c')$ with $(c',c)$, matching parameters identically. With $r$ moves remaining maintain integers $0\le a<b\le \ell+1$ with $b-a\ge 2^r+1$. Marked points of level at most $a$ are matched by the swap, and those of level at least $b$ by identity, even inside the translated sets. No marked point has level strictly between $a$ and $b$. Initially take $a=0,b=\ell+1$. A new point outside the open gap follows the prescribed rule. At a level $t$ inside the gap retain the longer of the two intervals $[a,t]$ and $[t,b]$ (either in a tie) as the new gap, matching by identity in the first case and by the swap in the second. Its length is at least $\lceil(2^r+1)/2\rceil=2^{r-1}+1$ for $r\ge1$. The rule works in either direction.

At zero moves the two marked regions are separated by at least two levels, so no edge or equality crosses between them. Within the lower region translations preserve differences on each side and no edge crosses sides. The upper region is fixed. Thus atomic formulas agree, and induction on formulas gives agreement through rank $q$. Only the first pair satisfies $\preceq_d$, a contradiction.

Finally syndeticity gives a finite list of corrections $0,d,\ldots,n_0d$ such that every lattice point can be moved into $\Delta_k$ by one of them. They all belong to some common $\Delta_s$, so $\Delta_{k+s}=d\mathbb Z$.
\end{proof}

This rules out every finite $E$, including $\{1\}$, which already gives successor.

\medskip
\noindent \textbf{Comparison with the full table.} Suppose the offsets are $E\cup\{0\}$ and $\Delta_j=d\mathbb Z$. The base-row test of Section~\ref{sec:6} still applies because it uses only the injectivity of $f$ and the presence of offset zero. Comparing each row with a base row therefore defines its translation on time. Quantify two lists of $j$ rows, with composite translations $\Phi,\Psi$ by $s_1,s_2$ respectively. Require
\[
\Phi(x)=\Psi(y)\quad\land\quad
\forall z\,\exists w\ \Phi(z)=\Psi(w).
\]
These are fixed finite compositions. The first condition gives $y-x=s_1-s_2$ and the second is equivalent to $s_1\ge s_2$, as one sees by taking $z=0$ and conversely setting $w=z+s_1-s_2$. Every nonnegative multiple of $d$ occurs by the assumption on $\Delta_j$, with zero offsets for padding. This defines chain order in the table. The formula uses the same rows twice, a choice unavailable after projection.

\begin{proposition}[counting witnesses]\label{res:9.3}
Suppose $G\subseteq dN$ and $D_G$ is definable from $D_E$. If some fixed $\tau\ge1$ satisfies
\[
\left|\{g\in G:g+h\in E\}\right|\ge \tau
\quad\Longleftrightarrow\quad h\ge0
\qquad(h\in d\mathbb Z),
\]
then $D_E$ defines $\preceq_d$.

\end{proposition}

\begin{proof}
Require at least $\tau$ distinct $z$ satisfying $D_G(y,z)\land D_E(x,z)$. Writing $g=z-y$ and $h=y-x$ gives the displayed test. If $h\notin d\mathbb Z$ even one witness is impossible because $E,G\subseteq dN$.
\end{proof}

\begin{example}[factorial intervals]\label{res:9.4}
Let $E=\bigcup_{n\ge1}([n!,2n!]\cap N)$. Then $\Delta_1=\mathbb Z$ by the unbounded interval lengths. Fix $j\ge1$. For large $n$, a sum of at most $j$ terms either uses only intervals up to the $n$th and is at most $2jn!$, or contains a term of size at least $(n+1)!$. The resulting gaps grow without bound, so no $\Sigma_j$ is cofinite. Nevertheless $D_E$ defines ordinary order.

Indeed, put $G=E\setminus(E+E)$. The formula
\[
D_G(y,z)\iff D_E(y,z)\land
\neg\exists w\,(D_E(y,w)\land D_E(w,z))
\]
uses only the observed relation. We have $G=\{1\}\cup\{n!:n\ge5\}$. Every point strictly past the left endpoint of its interval splits as its predecessor plus one. Also $2=1+1$, $6=3+3$ and $24=12+12$. For $n\ge5$ each element of $E$ below $n!$ is at most $2(n-1)!$, and $4(n-1)!<n!$. Finally $1$ cannot split because $0\notin E$.

For $h\ge0$ every sufficiently large factorial $g=n!$ satisfies $g+h\in E$. For $h=-a<0$, the choice $g=1$ fails. If $n!-a\in E$ for $n\ge5$, then
\[
(n-2)(n-1)!\le a<n!.
\]
These ranges are disjoint since the next lower endpoint is $(n-1)n!$. Thus there is at most one witness. Proposition~\ref{res:9.3} applies with $\tau=2$, proving that the sufficient condition of Proposition~\ref{res:9.1} is not necessary.

\end{example}

\noindent \textbf{Remaining question.} If $\Delta_j=d\mathbb Z$ for some $j$, must $D_E$ define $\preceq_d$ without parameters? If not, does allowing finitely many parameters suffice?

\section*{AI assistance}
\addcontentsline{toc}{section}{AI assistance}
\small
ChatGPT (GPT-6.3 Astra), including the use of Codex, was used throughout the initial research, proof development and verification, literature checks, drafting and revision. Codex was used for manuscript editing, LaTeX preparation, PDF compilation and consistency checks. Claude Opus 5.6 and Gemini 3.1 Pro provided AI-generated reviews, including proof checks and literature suggestions. Claude Opus 5.6 also proposed the two-copy encoding and a nonuniformity proof, the direct order test, extensions to cofinite delay sets, the isomorphism argument, the gcd--lcm reduction and the comparison with parameterized tables. Claude Opus 5.6 further suggested a logarithmic upper bound, the lower bound with parameters, and criteria using bounded sums and differences. Claude Opus 5.6 also suggested extending the parameter count to all sorts and contributed the full-table comparison, the witness test and the factorial-interval argument in Section~\ref{sec:9}. Its review of the exact rank proof and its formatting checks prompted changes to notation, exposition and layout. ChatGPT checked these proposals, developed the parameter count in Section~\ref{sec:6} and the necessity argument in Section~\ref{sec:7}, obtained the exact rank in Section~\ref{sec:8} using the incomparability test, and developed the finite game argument in Section~\ref{sec:9}.
\end{document}